\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amssymb}
\usepackage[expansion=false]{microtype}
\usepackage[letterpaper,textwidth=6.22in,textheight=8.8in,
            headheight=14pt,headsep=18pt]{geometry}
\usepackage[unicode,hidelinks,bookmarksnumbered=true,
            bookmarksopen=true,bookmarksopenlevel=1]{hyperref}
\allowdisplaybreaks[1]
\newtheorem*{mainanswer}{Main theorem}
\newtheorem{extension}{Theorem}

\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\newcommand{\doi}[1]{\href{https://doi.org/#1}{\nolinkurl{#1}}}

\newcommand{\R}{\mathbb R}
\newcommand{\PP}{\mathbb P}
\newcommand{\E}{\mathbb E}
\newcommand{\ind}{\mathbf 1}
\newcommand{\conv}{\Rightarrow}
\newcommand{\Var}{\operatorname{Var}}
\newcommand{\clip}{\operatorname{clip}}
\newcommand{\ii}{\mathrm i}

\hypersetup{
  pdftitle={A converse to Aldous's criterion for Brownian component masses},
  pdfauthor={Formal Network Science},
  pdfsubject={Recovering entrance conditions from the component law at one time},
  pdfkeywords={multiplicative coalescent, component masses, Brownian excursions, first passage}
}

\title[Brownian component masses]{A converse to Aldous's criterion for Brownian component masses}
\author{Formal Network Science}
\address{Formal Network Science. Correspondence to The-Anh Vu-Le at \url{https://vltanh.me/}}
\date{}

\begin{document}

\begin{abstract}
In a random graph with deterministic positive vertex weights $x_i$, join distinct
vertices independently with probabilities $1-\exp(-q x_i x_j)$, where $q>0$.
Aldous asked when the ranked component masses converge in distribution in
$\ell^2$ to the excursion lengths of reflected Brownian motion with parabolic
drift. His sufficient conditions are necessary. The limit at one fixed time
determines the normalized third moment, the critical shift and the
negligibility of the largest weight.

Independent marks turn total marked mass into a first-passage time up to a
deterministic shift. The decay rate of the early crossing probability
determines the Brownian variance. Its leading coefficient identifies the drift.
A persistent weight produces an upward jump that prevents some later crossings.

As an extension, fix a marking rate $s>0$. If total marked mass converges in
law to the time the unreflected path first hits $-s$, the entire ranked
vector converges to the Brownian limit.
\end{abstract}
\maketitle

\section{Introduction}
\subsection{The question}
Suppose that the only data left from a random graph are the masses of its connected
components, in decreasing order. How much of the input can their distribution reveal?
In the multiplicative random graph, a vertex of small mass can join large components.
The effect of such a vertex may survive even when its own mass tends to zero.

For each $n$ take a deterministic nonempty finite row $x=x^{(n)}$ of positive weights,
of arbitrary length, and a deterministic parameter $q=q_n>0$. Join distinct vertices
$i,j$ independently with probabilities
\[
  1-\exp(-q x_i x_j).
\]
The mass of a component is the sum of its vertex weights. Write $Z_n=Z(x,q)$ for
the decreasing list of component masses, padded with zeros. Put
$\sigma_j=\sum_i x_i^j$ and $x_*=\max_i x_i$.

Fix $t\in\R$. For standard Brownian motion $B$ on $[0,\infty)$, set
\[
 W_t(u)=B(u)+tu-u^2/2,\qquad
 D_t(u)=\sup_{0\le w\le u}(-W_t(w)).
\]
The reflected path $W_t+D_t$ records height above the running minimum. Let $X(t)$
list the lengths of its excursions away from zero in decreasing order, with
multiplicities. Aldous \cite[Proposition~4, p.~817]{A} gave conditions for
$Z_n\conv X(t)$ in $\ell^2$. In 1997 he asked \cite[\S6.5(2), p.~851]{A},
``Find exact necessary and sufficient conditions in Proposition 4.''

\subsection{The answer}
All the conditions in the proposition are necessary. In particular, observing the limit
at one fixed $t$ detects a single input weight on the scale of $\sigma_2$.

\begin{mainanswer}
For the graphs above, $Z_n\conv X(t)$ in $\ell^2$ if and only if
\begin{equation}\label{eq:target}
 \frac{\sigma_3}{\sigma_2^3}\longrightarrow 1,\qquad
 q-\frac{1}{\sigma_2}\longrightarrow t,\qquad
 \frac{x_*}{\sigma_2}\longrightarrow 0 .
\end{equation}
\end{mainanswer}

These are exactly (8), (9) and (10) of \cite{A}, in the order given there.
They fix the mass scale, the position in the critical window and the negligibility
of individual vertices. The conclusion concerns the graph on the supplied row.
Aldous raised the possibility of discarding large entries. Deleting them before
forming the graph can change the limiting law, as the example in the discussion
shows.

\subsection{Extensions}
Can a scalar observation detect the same conditions? Fix $s>0$. Independently
of the edges, mark each vertex $i$ with probability $1-e^{-s x_i}$, independently
across vertices. Let $Y_n(s)$ be the total mass of all components containing a
mark, counting each component once. Write
\[
 T_t(s)=\inf\{u\ge0:W_t(u)\le-s\}.
\]
\begin{extension}[A single marking rate]\label{ext:mark}
For any one fixed $s>0$,
\[
       Y_n(s)\conv T_t(s) \quad\Longleftrightarrow\quad \eqref{eq:target}.
\]
\end{extension}

The law on the left averages over the graph and the marks. Convergence to this
particular first-passage law forces the entire ranked vector to converge
to $X(t)$. At $s=0$ the marked mass is always zero and carries no information.

\subsection{Prior work}
Aldous's exploration \cite[\S3]{A} gives the implication from \eqref{eq:target}
to the Brownian mass limit. The discussion on p.~817 of \cite{A} singles out the
necessity of the maximum-weight condition. Aldous and Limic
\cite[Theorems~2--4]{AL} characterize the extreme eternal multiplicative
coalescents by their behavior in the remote past and represent their marginals by
excursions of paths with Brownian and jump parts. Their Proposition~7 gives
convergence from assumptions on a sequence of inputs. The marking operation here
retains the mass of one color in the construction of \cite[\S1.4]{AL}.

Limic \cite[\S2]{L} uses simultaneous exponential explorations to couple graphs
at different times. Broutin, Duquesne and Wang \cite[Proposition~2.1]{BDW}
obtain convergence criteria involving a single marginal of a driving L\'evy
process. Our observation is made after the exploration has grouped the
vertices into components and lost their order. Even the exploration time at
which a given component started is unavailable.

\subsection{Proof strategy}
A component of mass $z$ avoids a mark with probability $e^{-sz}$.
The same exponential appears when a queue spends time $s/q$ looking for
vertices. Serving every vertex it finds, and then every vertex discovered
during service, turns the marked mass into a first-passage time.

How can crossings of just one level $s$ reveal the input?
First the two tails of the passage time force $q$ to diverge. Comparing the
chances of an early and a late crossing then bounds the drift and the cubic
sum of the scaled weights $qx_i$. On subsequences, small weights give a Brownian
part and persistent weights give upward jumps. Fast crossings recover the
Brownian variance from their exponential rate. Their leading coefficient bounds
the total compensation of the jumps and identifies the remaining drift. At that
drift even one upward jump prevents some crossings that Brownian motion would make.

For sufficiency, nested marks give a direct way to recover the
ranked masses. As the marking rate increases, each component is counted at its
first mark. Sorting the mass increments approximates the list of component
masses and, on the Brownian side, the list of excursion lengths.

\section{Proof of the main theorem}

Sufficiency is \cite[Proposition~4]{A}. Section~\ref{sec:reconstruct} gives a proof
by sampling first passages. For necessity we use an array satisfying
\eqref{eq:target} as a reference. If another array has the same limiting mass
law, their marked masses have the same limit. We identify this limit and
recover the input from it.

\subsection{Marking and first passage}
For a nonnegative $z\in\ell^2$ define
\[
 Y_s(z)=\sum_i z_i\ind_{\{E_i\le s z_i\}},
\]
where the $E_i$ are independent exponential variables of mean one, independent
of $z$. The sum is finite almost surely since its conditional mean is at most
$s\|z\|_2^2$.

\begin{lemma}\label{lem:mass-transfer}
The law of $Y_s(z)$ is weakly continuous in $z$. For random $z$,
weak convergence of the input laws in $\ell^2$ implies weak convergence
of the marked laws. In particular $Y_n(s)$ has the law of $Y_s(Z_n)$.
\end{lemma}
\begin{proof}
For deterministic $z^{(k)}\to z$, finite initial sums converge almost surely
under common clocks. The expected tail beyond index $m$ is at most
$s\sum_{i>m}(z^{(k)}_i)^2$, uniformly small for large $m$ by norm convergence.
Taking expectations of a bounded continuous test therefore gives a bounded
continuous function of the input. Apply this function to the random inputs.
Conditional on the graph, the events of avoiding marks in distinct components
are independent, with probabilities $e^{-sz_i}$ for component masses $z_i$.
\end{proof}

Use the scaled weights $y_i=q x_i$ and independent clocks $a_i$ of rates $y_i$.
Set
\[
 A_n(w)=\sum_i y_i\ind_{\{a_i\le w\}}-qw,\;
 D^{(n)}(u)=\sup_{0\le w\le u}(-A_n(w)),\;
 R_n(s)=\inf\{w\ge0:A_n(w)\le-s\}.
\]

\begin{lemma}\label{lem:queue}
Start with $w_0=s/q$ and set
$w_{j+1}=s/q+\sum_{a_i\le w_j}x_i$. This iteration stabilizes at $R_n(s)$,
where $A_n(R_n(s))=-s$. Almost surely, for all $u\ge0$,
$R_n(s)\le u$ if and only if $D^{(n)}(u)\ge s$.
\end{lemma}
\begin{proof}
The sets of arrivals increase. Each strict enlargement adds a vertex, and the
first equality forces stationarity. Any crossing time bounds $w_0$ from above
and hence bounds every iterate, by induction. The fixed point gives equality
in the crossing condition. The argument allows nonnegative weights and arbitrary
real arrival times. In the random model a left limit of $-A_n$ at an arrival
can equal $s$ only at a time $s/q+\sum_{i\in I}x_i$ for a subset $I$.
Almost surely all arrivals avoid these finitely many times. Between arrivals
the path $-A_n$ increases linearly, which proves the last assertion even if
a supremum is unattained.
\end{proof}

\begin{lemma}\label{lem:graph-queue}
With $F_n(u)=\PP\{Y_n(s)\le u\}$ we have
\[
 Y_n(s)\ \stackrel{\rm law}{=}\ R_n(s)-s/q,\qquad
 \PP\{D^{(n)}(u)\ge s\}=F_n(u-s/q)\quad (u\ge0).
\]
\end{lemma}
\begin{proof}
Give vertices independent mark times of rates $x_i$. In a set $S$ of vertices,
consider the vertices reached by marks by time $s$ in the induced graph.
Compare this set with the final set of arrivals in Lemma~\ref{lem:queue}
for the queue restricted to $S$. Write $x(B)=\sum_{i\in B}x_i$.

In either experiment, for a specified proper subset $B\subset S$ to be the final
set, the experiment restricted to $B$ must reach all of $B$. In the graph there
must be no mark outside $B$ in $S$ and no edge across the cut. In the queue every
outside clock in $S$ must exceed $s/q+x(B)$. These exterior conditions suffice
and are independent of the experiment on $B$. Both have probability
\[
                 \exp\{-x(S\setminus B)(s+q x(B))\}.
\]
Induction on $|S|$ gives agreement on every proper subset and subtraction
gives agreement on $S$. Apply Lemma~\ref{lem:queue} to the whole row.
\end{proof}

\subsection{Crossing probabilities for the reference path}
Write $p(u)=\PP\{T_t(s)\le u\}$ and let $\bar\Phi$ denote the upper tail of the
standard normal distribution. We will use both the exponential rate and the
leading constant in a small-time estimate. The distinction matters when
identifying the linear drift.

\begin{lemma}\label{lem:wiener}
For $s>0$, the time $T_t(s)$ is positive, finite and atomless. For every $u>0$,
\[
 p(u)=\PP\{D_t(u)\ge s\}=\PP\{D_t(u)>s\},\qquad
 0<p(1/2)<p(1)<p(2)<1.
\]
For some $C,K>0$,
\begin{equation}\label{eq:tails}
 p(1/v)\ge e^{-Cv}\quad(v\ge1),\qquad
 1-p(u)\ge e^{-Ku^3}\quad(u\text{ sufficiently large}).
\end{equation}
For fixed $a,\delta\in\R$, as $u\downarrow0$,
\begin{equation}\label{eq:reflection}
 \PP\{D_a(u)\ge s+\delta u\}
 \sim \frac{2\sqrt u}{s\sqrt{2\pi}}
       \exp\left(-\frac{s^2}{2u}-s(a+\delta)\right).
\end{equation}
The same asymptotic holds for strict crossing.
\end{lemma}
\begin{proof}
Continuity and $B(u)/u\to0$ almost surely give positivity and finiteness.
A hit at a deterministic positive time requires a Gaussian variable to take a
prescribed value. For the maximum, split the interval at a rational $v\in(0,u)$.
The maximum on $[v,u]$ is a sum of $-B(v)$ and an independent variable,
so has no atom. Every positive maximum on $[0,u]$ is such a maximum for some $v$.
Strict increase of $p$ and positive survival follow from positive probability
of uniform neighborhoods of prescribed continuous Brownian paths starting at zero
on compact intervals. For this support fact, approximate the path by a polygon,
require the Gaussian increments to follow its vertices within a small tolerance,
and bound the fluctuations around each chord. The bridges are independent of
the endpoints. On a fine enough partition each has positive probability to stay
within the tolerance by Brownian scaling and continuity.

At positive time $u$, the terminal tail
$\bar\Phi((s+tu-u^2/2)/\sqrt u)$ is a lower bound for $p(u)$.
This gives the first part of \eqref{eq:tails} by the Gaussian tail estimate.
For the second, shift Brownian motion by $mw$, $m=u+|t|$, on $[0,u]$.
The shifted path with drift $tw-w^2/2$ stays above $-s$ if
$\inf_{w\le u} B(w)>-s/2$ and $0<B(u)\le1$. By reflection the probability
of this event is
\[
 \frac1{\sqrt{2\pi u}}\int_0^1
       (e^{-y^2/(2u)}-e^{-(y+s)^2/(2u)})\,dy\asymp u^{-3/2}.
\]
The density for changing back is $e^{-m B(u)-m^2u/2}$ on the unshifted
coordinates, at least $e^{-m-m^2u/2}$ there. This proves the lower bound.

For Brownian motion with constant drift $-a$ the crossing probability at
height $h>0$ by time $u$ is
\[
 \bar\Phi((h+au)/\sqrt u)+e^{-2ah}\bar\Phi((h-au)/\sqrt u).
\]
Indeed, weight paths by $e^{-a B(u)-a^2u/2}$ and reflect the part after first
hitting $h$ for paths ending below $h$. The quadratic term bounds the desired
probability between this expression at $h=s+\delta u$ and at
$h=s+\delta u-u^2/2$. For either height the terms have the same equivalent,
by $\bar\Phi(x)\sim e^{-x^2/2}/(x\sqrt{2\pi})$ as $x\to\infty$.
This proves \eqref{eq:reflection}.
\end{proof}

\subsection{Why the time parameter diverges}
The observed distribution controls the input even before the size of the
service shift $s/q$ is known. Put
\[
 U_r=\sum_i x_i\ind_{\{a_i\le r/q\}},\qquad
 L(v)=\sum_i x_i\min(v^2 x_i,1).
\]
The summands in $U_r$ are independent, with inclusion probabilities $1-e^{-r x_i}$.

\begin{lemma}\label{lem:clock-test}
For $u>0$,
\[
 F_n(u)\le\PP\{U_s\le u\},\qquad 1-F_n(u)\le\PP\{U_{s+qu}>u\}.
\]
For $v\ge1$, $r,\theta\ge0$ and $x_*\le M$,
\begin{align}
 \E e^{-v^2 U_s}&\le \exp\left\{-\frac{sL(v)}{2(1+sM)}\right\},\label{eq:negative}\\
 \E e^{\theta U_r}&\le
 \exp\left\{\left(\theta+\frac{r\theta e^{\theta/v^2}}{v^2}\right)L(v)\right\}.
 \label{eq:positive}
\end{align}
\end{lemma}
\begin{proof}
In Lemma~\ref{lem:graph-queue}, the first iterate already adds $U_s$ to the
initial time. If $U_{s+qu}\le u$, the path has crossed by $s/q+u$.
The transform at any real $b$ is
\[
 \E e^{bU_r}=\prod_i\left(1+(1-e^{-rx_i})(e^{b x_i}-1)\right).
\]
For $b=-v^2$ and $r=s$, use $1-e^{-sx_i}\ge sx_i/(1+sM)$,
$1-e^{-v^2x_i}\ge\min(v^2x_i,1)/2$ and $1-z\le e^{-z}$.
For $b=\theta$, the log factor is at most $\theta x_i$ if $v^2x_i\ge1$.
Otherwise it is at most $r\theta e^{\theta/v^2} x_i^2$, proving \eqref{eq:positive}.
\end{proof}

\begin{proposition}\label{prop:escape}
If $F_n(u)\to p(u)$ for every $u>0$, then $q\to\infty$ and
\begin{equation}\label{eq:shift}
          \PP\{D^{(n)}(u)\ge s\}\longrightarrow p(u)\qquad(u>0).
\end{equation}
\end{proposition}
\begin{proof}
The weights are bounded. Indeed, for $x_*>1$ the bound in
Lemma~\ref{lem:clock-test} gives $F_n(1)\le e^{-s x_*}$, while $p(1)>0$.
For each fixed $v\ge1$, by Lemma~\ref{lem:wiener},
\[
 \E e^{-v^2U_s}\ge e^{-v}F_n(1/v)\ge \tfrac12 e^{-(C+1)v}
\]
eventually. Thus \eqref{eq:negative} gives $\limsup_n L(v)\le C_1 v$,
with $C_1$ independent of $v$.

Suppose $q\le Q$ along a subsequence. Fix $b>0$, $R\ge1$ and $u\ge\sqrt R$.
Use the exponential Markov inequality in Lemma~\ref{lem:clock-test} with
$v=u/\sqrt R$, $\theta=b u^2$ and $r=s+qu$. Passing to the limit along
the subsequence gives
\[
 \log(1-p(u))\le -bu^3+C_1bu^3/\sqrt R
                   +C_1(s+Qu)b e^{bR}u\sqrt R.
\]
Divide by $u^3$ and send $u\to\infty$, then $R\to\infty$.
The lower bound in \eqref{eq:tails} would give $b\le K$ for every $b$.
Hence $q\to\infty$. Monotonicity of $F_n$ and continuity of $p$ give
$F_n(u-s/q)\to p(u)$, proving \eqref{eq:shift} by Lemma~\ref{lem:graph-queue}.
\end{proof}

\subsection{Compactness from a single level}
We need bounds on the scaled cubic sum and the residual drift
\[
 b_n=\sum_i y_i^3,\qquad \tau_n=\sum_i y_i^2-q .
\]
A second difference of the mean removes its linear term. Write
\[
 d(u)=\E A_n(u)=\sum_i y_i(1-e^{-uy_i})-qu,\qquad
 S=\sum_i y_i\min(y_i,1)^2 .
\]

\begin{lemma}\label{lem:curvature}
We have $S\le4(2d(1)-d(2))$. If $K,e\ge0$, $d(2)\ge-K-e$ and $d(u)\le e$
at some $u\in[1/2,1]$, then $|d(1)|+S\le5K+22e$. Moreover,
\[
         b_n\le (1+S)^2 S,\qquad 0\le \tau_n-d(1)\le b_n.
\]
\end{lemma}
\begin{proof}
The second difference is $\sum_i y_i(1-e^{-y_i})^2$. Use
$1-e^{-z}\ge\min(z,1)/2$ for $z\ge0$. Concavity gives
$d(2)/2\le d(1)\le d(u)/u\le2e$. Consequently
$S\le4(K+5e)$ and $|d(1)|\le K+2e$.
Each $y_i$ above one contributes its full value to $S$, so
$y_i\le(1+S)\min(y_i,1)$. The last estimate follows by summing
$0\le y_i(y_i-1+e^{-y_i})\le y_i^3$.
\end{proof}

\begin{lemma}\label{lem:clock-estimate}
For an absolute constant $C$,
\[
              \E\sup_{1/2\le u\le2}|A_n(u)-d(u)|^2\le C S.
\]
\end{lemma}
\begin{proof}
For $y_i\le1$ use the arrival indicators and for $y_i>1$ the negatives of
the survival indicators. For either family $I_i(u)$ of unsigned indicators,
an independent copy and independent fair signs $\epsilon_i$ give
\[
 \E\sup_u\Big|\sum_i y_i(I_i(u)-\E I_i(u))\Big|^2
 \le4\E\sup_u\Big|\sum_i\epsilon_i y_i I_i(u)\Big|^2 .
\]
Indeed Jensen's inequality permits replacing expectations by the copy.
The differences can be signed independently, then split by the squared
triangle inequality. Given the clocks, the signed sums are partial sums in
time order for arrivals and reverse time order for survivals. Doob's inequality
bounds the right side by $16\sum_i y_i^2\PP\{I_i\text{ ever equals }1\}$.
Use $2y_i$ for the small-weight probabilities and $e^{-y_i/2}$ for the large
ones. Since $z e^{-z/2}$ is bounded, adding the two estimates with the squared
triangle inequality proves the assertion.
\end{proof}

\begin{proposition}\label{prop:compact}
If $F_n(u)\to p(u)$ for all $u>0$, then $\sup_n (|\tau_n|+b_n)<\infty$.
\end{proposition}
\begin{proof}
By Proposition~\ref{prop:escape} and Lemma~\ref{lem:wiener}, each of
\[
           D^{(n)}(2)<s,\qquad D^{(n)}(1/2)<s\le D^{(n)}(1)
\]
has probability bounded below by some $\rho>0$ eventually. Choose $L$ with
$C/L^2<\rho$ in Lemma~\ref{lem:clock-estimate}. Each event separately intersects
the event of uniform error at most $e=L\sqrt S$. The first gives
$d(2)\ge-s-e$. The second gives $d(u)\le e$ for some $u\in[1/2,1]$ since
$-A_n$ takes a positive value there. These statements about $d$ are deterministic.
Lemma~\ref{lem:curvature} gives
\[
            |d(1)|+S\le5s+22L\sqrt S,
\]
which bounds $S$, $|d(1)|$ and hence $b_n$ and $|\tau_n|$.
\end{proof}

\subsection{What can remain in a subsequential limit?}
Order the $y_i$ decreasingly, starting at $i=0$, and pad by zeros.
Under Proposition~\ref{prop:compact} every subsequence has a further subsequence
on which
\begin{equation}\label{eq:profile}
      \tau_n\to\tau,\qquad b_n\to b,\qquad y_i\to c_i\quad(i\ge0).
\end{equation}
Indeed, each coordinate is bounded by $b_n^{1/3}$ and we can extract diagonally.
Passing first to finite sums gives
\[
              K=\sum_i c_i^3\le b,\qquad \kappa=b-K\ge0 .
\]
The limiting profile retains every persistent weight. The difference $\kappa$
is the cubic mass carried by weights that vanish individually.

Let $\xi_i$ be independent exponential clocks of rates $c_i$, independent of
$B$, and ignore zero weights. Put
\begin{equation}\label{eq:driver}
 J_m(w)=\sum_{i<m}c_i(\ind_{\{\xi_i\le w\}}-c_i w),\qquad
 A(w)=\sqrt\kappa B(w)+\tau w-\kappa w^2/2+J(w)
\end{equation}
where $J$ is the limit of $J_m$ described next. Write
$D_A(u)=\sup_{0\le w\le u}(-A(w))$.

\begin{lemma}\label{lem:driver-paths}
The sums $J_m$ converge in probability uniformly on compact intervals to a
right-continuous process with left limits. For $Z=J(u)-J_m(u)$ and
$K_m=\sum_{i\ge m}c_i^3$,
\[
       -u^2K_m/2\le\E Z\le0,\qquad \Var Z\le uK_m.
\]
The residual is independent of $B$ and of the clocks with $i<m$.
\end{lemma}
\begin{proof}
For a finite group of clocks the stated bounds follow by independence and
$0\le z-1+e^{-z}\le z^2/2$ for $z\ge0$. They imply convergence in $L^2$ at
each fixed time. The negative of each compensated sum is a submartingale for
the filtration of observed arrivals, since the conditional probability of
a new arrival in an interval of length $h$ is at most $c_i h$.
For a right-continuous submartingale $M$ starting at zero,
\[
               \PP\{\sup_{w\le u}|M(w)|>a\}\le 2\E|M(u)|/a
               \quad(a>0).
\]
On a finite grid, stop at the first value above $a$, or at the end if there
is none, and compare with the final value on the crossing event.
For values below $-a$, nonnegative mean at the stopped time bounds
$a$ times the crossing probability by the terminal integral over no crossing.
Take dense grids including $u$. Applying this to differences of prefixes gives
the uniform Cauchy bound in probability. Choose a subsequence with summable
probabilities of successive uniform errors greater than $2^{-j}$ on $[0,j]$.
Its almost sure locally uniform limit defines $J$. At each time the $L^2$
bounds pass to this limit. The residual uses only the remaining clocks.
\end{proof}

\begin{theorem}\label{thm:profile-supremum}
Under \eqref{eq:profile} the finite-dimensional distributions of $-A_n$ converge
to those of $-A$. For every $u>0$, $D^{(n)}(u)\conv D_A(u)$.
\end{theorem}
\begin{proof}
\emph{Finite observations.}
For a grid $0=v_0<\cdots<v_l$ let $h_j=v_{j+1}-v_j$ and use real Fourier
variables $r_j$ for the increments. Define
\[
 P=\ii\sum_{j<l}r_j h_j,\qquad
 Q=\sum_{j<l}\left(\ii r_j h_j(v_j+h_j/2)-r_j^2h_j/2\right).
\]
The linear drift of $-A_n$ contributes $e^{-\tau_n P}$.
The negative compensated contribution from a single clock of rate $y$ has
characteristic function
\[
 f(y)=e^{P y^2}\left(1+\sum_{j<l}(e^{-v_j y}-e^{-v_{j+1} y})
                                  (e^{-\ii r_j y}-1)\right).
\]
The clock can ring in at most one interval. Expanding its interval
probability as $h_jy-h_j(v_j+h_j/2)y^2+O(y^3)$, the quadratic term inside
the parentheses is $-P y^2$. It cancels, leaving
\[
                   f(y)=e^{Qy^3}+o(y^3)\qquad(y\downarrow0).
\]
Both factors have modulus at most one. For any $\epsilon>0$ the error in
replacing every factor beyond a sufficiently long prefix by $e^{Qy_i^3}$
is at most $\epsilon b_n$ for all large $n$, by telescoping and the ordering.
For a fixed prefix of length $m$, the resulting product including the drift
tends to
\[
      e^{-\tau P}\prod_{i<m} f(c_i)\,
        \exp\left(Q\left(b-\sum_{i<m}c_i^3\right)\right).
\]
As $m\to\infty$, Lemma~\ref{lem:driver-paths} identifies the product of
the clock factors. The remaining factor $e^{\kappa Q}$ is the characteristic
function of the increments of $-\sqrt\kappa B(w)+\kappa w^2/2$.
The continuity theorem gives the asserted convergence.

\emph{Between observations.}
A large downward jump of $-A_n$ may occur just after a high point.
It suffices to bound upward increments from the left endpoint of each cell.
For $v\ge0$ and $h,\theta>0$,
\begin{align}
 &\PP\left\{\sup_{0\le w\le h}\big(-A_n(v+w)+A_n(v)\big)>\epsilon\right\}
 \notag\\
 &\qquad\le
 \exp\left\{-\theta(\epsilon-|\tau_n|h)
   +h b_n\big(\theta^2/2+\theta(v+h/2)\big)\right\}.
 \label{eq:mesh}
\end{align}
Indeed, subtract the linear drift. The remaining increment is a
submartingale in $w$ by the same conditional arrival estimate as in
Lemma~\ref{lem:driver-paths}. Apply the exponential maximal inequality.
For a single clock the arrival probability $p_y=e^{-vy}(1-e^{-hy})$
satisfies $hy-h(v+h/2)y^2\le p_y\le hy$. Its terminal log moment is at most
\[
 \theta h y^2-p_y(1-e^{-\theta y})
        \le h\big(\theta^2/2+\theta(v+h/2)\big)y^3 .
\]
Here one uses the lower estimate on $p_y$ in the linear term and the upper
one in the quadratic term. Summing gives \eqref{eq:mesh}.

Take $k^2$ equal cells in $[0,u]$ and $\theta=k$.
The probability that the supremum exceeds the grid maximum by more than
$\epsilon$ is at most $k^2\exp(-k\epsilon+O_u(1))$ uniformly in the row.
For the limiting path the grid maxima converge almost surely to the supremum,
by right continuity and inclusion of $u$. Apply finite-dimensional convergence
on each grid and then let $k\to\infty$, for instance on bounded Lipschitz tests.
\end{proof}

\begin{corollary}\label{cor:reference}
Under \eqref{eq:target} we have $q\to\infty$, $\tau_n\to t$, $b_n\to1$,
$y_0\to0$ and $Y_n(s)\conv T_t(s)$ for each fixed $s>0$.
In particular $Y_s(X(t))$ has the law of $T_t(s)$.
\end{corollary}
\begin{proof}
The inequality $\sigma_3\le x_*\sigma_2$ implies
$\sigma_2\le(x_*/\sigma_2)/(\sigma_3/\sigma_2^3)\to0$.
Hence $q\to\infty$ and $q\sigma_2\to1$. Use
$\tau_n=q\sigma_2(q-1/\sigma_2)$, $b_n=(q\sigma_2)^3\sigma_3/\sigma_2^3$
and $y_0=q\sigma_2(x_*/\sigma_2)$. The profile in
Theorem~\ref{thm:profile-supremum} has $\kappa=1$ and $c_i=0$.
Lemma~\ref{lem:wiener} removes any distinction between strict and weak
crossing at $s$. Thus $R_n(s)\conv T_t(s)$ by Lemma~\ref{lem:queue},
and the shift in Lemma~\ref{lem:graph-queue} tends to zero.

For existence of a reference array take $j^3$ weights $j^{-2}$,
$q=j+t$ for large $j$, with arbitrary positive parameters in the initial rows.
Here $\sigma_2=1/j$, $\sigma_3=1/j^3$ and $x_*/\sigma_2=1/j$.
By sufficiency and Lemma~\ref{lem:mass-transfer} the same marked laws converge
to the law of $Y_s(X(t))$.
\end{proof}

\subsection{The exponential rate determines the Brownian variance}
Suppose $F_n(u)\to p(u)$ for every $u>0$. Take a subsequential profile
as in \eqref{eq:profile} using Proposition~\ref{prop:compact}.
By Proposition~\ref{prop:escape}, Theorem~\ref{thm:profile-supremum} and the
open and closed set bounds for weak convergence,
\begin{equation}\label{eq:sandwich}
  \PP\{D_A(u)>s\}\ \le\ p(u)\ \le\ \PP\{D_A(u)\ge s\}\qquad(u>0).
\end{equation}
This leaves room for atoms in the limiting supremum law.

\begin{lemma}\label{lem:prefix-upper}
For $\theta,u>0$ let
\[
 f_*(\theta)=\sum_i c_i(\theta c_i-1+e^{-\theta c_i}).
\]
Then $f_*(\theta)=o(\theta^2)$ as $\theta\to\infty$, and
\begin{equation}\label{eq:upper}
 \PP\{D_A(u)\ge s\}\le
 \exp\left\{-\theta(s-|\tau|u-\kappa u^2/2)
       +\kappa\theta^2u/2+u f_*(\theta)+u^2\theta K/2\right\}.
\end{equation}
\end{lemma}
\begin{proof}
After division by $\theta^2$, each summand tends to zero and lies between
zero and $c_i^3/2$. The summable bound proves the first assertion.
For a finite prefix, $-\sqrt\kappa B-J_m$ is a submartingale as in
Lemma~\ref{lem:driver-paths}. Exponentiate and apply the maximal inequality.
The Gaussian log moment is $\kappa\theta^2u/2$. The contribution of a clock of
rate $c$ to the log moment of $-J_m$ is
\[
 \theta u c^2+\log\big(1-(1-e^{-uc})(1-e^{-\theta c})\big)
 \le uc(\theta c-1+e^{-\theta c})+u^2\theta c^3/2,
\]
using $1-e^{-uc}\ge uc-u^2c^2/2$ and $1-e^{-\theta c}\le\theta c$.
Apply this estimate at level $s-\delta$ with $\delta>0$. Uniform convergence in
probability of the prefixes on $[0,u]$ gives the bound for the weak crossing at
$s$ with slack $\delta$. Send $\delta$ to zero.
\end{proof}

\begin{lemma}\label{lem:variance}
Every profile satisfying \eqref{eq:sandwich} has $\kappa=1$.
\end{lemma}
\begin{proof}
Lemma~\ref{lem:wiener} gives $u\log p(u)\to-s^2/2$ as $u\downarrow0$.
Use $\theta=s/u$ in Lemma~\ref{lem:prefix-upper} and take the same limit in the
upper bound from \eqref{eq:sandwich}. We obtain
\[
                    -s^2/2\le-s^2+\kappa s^2/2 .
\]
In particular $\kappa\ge1$. Conversely, at the terminal time $u$,
$J(u)\to0$ in probability by Lemma~\ref{lem:driver-paths} and is independent
of $B$. For $\epsilon>0$,
\[
 p(u)\ge\PP\{A(u)<-s\}
 \ge\PP\{J(u)\le\epsilon\}
     \bar\Phi\left(\frac{s+\epsilon+\tau u-\kappa u^2/2}{\sqrt{\kappa u}}\right).
\]
Hence $-s^2/2\ge-(s+\epsilon)^2/(2\kappa)$. Let $\epsilon\downarrow0$.
\end{proof}

\subsection{The coefficient determines the drift}
Compensation in \eqref{eq:driver} conceals a possible infinite sum of squares.
We first bound each partial sum by excluding arrivals of that prefix before a
very early crossing.

\begin{lemma}\label{lem:short-budget}
Under \eqref{eq:sandwich}, $C=\sum_i c_i^2$ is finite.
\end{lemma}
\begin{proof}
Write $C_m=\sum_{i<m} c_i^2$, $Z=J(u)-J_m(u)$ and
$h=s+(\tau-C_m)u-u^2/2$. By Lemma~\ref{lem:variance} the Brownian variance
rate is one. On the event of no prefix arrival the compensation of the prefix
is $-C_m u$. The strict terminal crossing on this event gives
\begin{equation}\label{eq:terminal}
 p(u)\ge e^{-u\sum_{i<m}c_i}\,\E\bar\Phi((h+Z)/\sqrt u),
\end{equation}
using independence in Lemma~\ref{lem:driver-paths}.

For $0<u\le1$ we have $\E Z\le0$ and $\E Z^2\le u(K+K^2/4)$.
Put $Z'=\max(Z,-s/2)$. Since $Z'-Z\le 2 Z^2/s$,
$\E Z'\le Lu$ for $L=2(K+K^2/4)/s$, uniformly in $m$.
For fixed $m$ and small $u$, $h>s/2$. Increasing $Z$ to $Z'$ lowers
the tail and places its argument on the convex half-line. Jensen's inequality
therefore bounds the expectation in \eqref{eq:terminal} below by
$\bar\Phi((h+Lu)/\sqrt u)$. Compare \eqref{eq:terminal} with
\eqref{eq:reflection} at $a=t,\delta=0$. The terminal Gaussian tail
has half the prefactor of the crossing probability. Letting $u\downarrow0$
at fixed $m$ yields
\[
                    e^{s(C_m-\tau-L+t)}\le 2.
\]
The increasing partial sums are bounded independently of $m$.
\end{proof}

\begin{proposition}\label{prop:identify}
The only profile satisfying \eqref{eq:sandwich} has
$\tau=t$, $b=1$ and $c_i=0$ for every $i$.
\end{proposition}
\begin{proof}
By Lemmas~\ref{lem:variance} and~\ref{lem:short-budget},
\[
 A(w)=W_a(w)+V(w),\qquad a=\tau-C,\qquad
 V(w)=\sum_i c_i\ind_{\{\xi_i\le w\}}.
\]
The sum is nondecreasing and finite on compact intervals since
$\E V(u)\le u C$. Moreover $V(u)/u\to0$ in probability as $u\downarrow0$.
Each fixed prefix vanishes with probability tending to one and the expected
normalized remainder is at most $\sum_{i\ge m}c_i^2$.
Independence yields, for every $\epsilon>0$,
\[
 \PP\{V(u)\le\epsilon u\}\PP\{D_a(u)>s+\epsilon u\}
       \le p(u)\le\PP\{D_a(u)\ge s\}.
\]
Divide by $2\sqrt u\,e^{-s^2/(2u)}/(s\sqrt{2\pi})$ and use
Lemma~\ref{lem:wiener}. We get
$e^{-s(a+\epsilon)}\le e^{-st}\le e^{-sa}$, so $a=t$.

In this coupling $D_A\le D_t$. If $c_0>0$, consider the event
\[
    \xi_0\le1/2,\qquad D_t(1/2)<s<D_t(1)<s+c_0/2 .
\]
Its probability is positive by independence and Brownian support.
For example, prescribe $-W_t$ near a straight line starting at zero and
ending strictly between $s$ and $\min(2s,s+c_0/2)$.
On this event the early values of $-A$ stay uniformly below $s$, and from
half time onward the jump removes at least $c_0$. Thus $D_A(1)<s$ even
though $D_t(1)>s$. This contradicts $p(1)\le\PP\{D_A(1)\ge s\}$.
Ordering gives $c_i=0$ for all $i$, and the formulas for $a,\kappa$ give
$\tau=t$ and $b=1$.
\end{proof}

\subsection{Return to the original weights}
\begin{proposition}\label{prop:converse}
If the observed probabilities $F_n(u)$ tend to $p(u)$ for every $u>0$
at one fixed $s>0$, then \eqref{eq:target} holds.
\end{proposition}
\begin{proof}
Propositions~\ref{prop:escape} and~\ref{prop:compact} give $q\to\infty$
and a convergent profile along a further subsequence of every subsequence.
By Theorem~\ref{thm:profile-supremum}, each such profile satisfies
\eqref{eq:sandwich}. Proposition~\ref{prop:identify} therefore gives
\[
       q^2\sigma_2-q\to t,\qquad q^3\sigma_3\to1,\qquad q x_*\to0
\]
along the full sequence. Since $q\sigma_2=1+\tau_n/q\to1$, divide the
expressions by $q\sigma_2$, $(q\sigma_2)^3$ and $q\sigma_2$, respectively.
\end{proof}

\begin{corollary}\label{cor:common}
If two arrays have the same weak limit of ranked masses in $\ell^2$ and one
satisfies \eqref{eq:target}, so does the other.
\end{corollary}
\begin{proof}
Their marked laws have the same limit by Lemma~\ref{lem:mass-transfer}.
Corollary~\ref{cor:reference} identifies it as the law of $T_t(s)$, which is
atomless by Lemma~\ref{lem:wiener}. Apply Proposition~\ref{prop:converse}.
\end{proof}

For $Z_n\conv X(t)$, take the equal-weight reference array of
Corollary~\ref{cor:reference}. Its limit is $X(t)$ by Aldous's proposition.
Corollary~\ref{cor:common} proves necessity and hence the main theorem.

\section{A single marking rate and the recovery of ranked masses}\label{sec:reconstruct}
Convergence of $Y_n(s)$ to $T_t(s)$ in law at one fixed positive rate
gives all the hypotheses of Proposition~\ref{prop:converse}, since $T_t(s)$ is atomless. Conversely,
Corollary~\ref{cor:reference} derives this convergence from \eqref{eq:target}.
This proves Theorem~\ref{ext:mark}.

We give a direct derivation of the ranked limit from this criterion. Once
the input satisfies \eqref{eq:target}, one can introduce marks at every
rate on the same graph. The dependence across rates reveals the individual
component masses. For this argument we use only the first assertion of
Corollary~\ref{cor:reference}, proved from the profile limit alone.

\subsection{Nested marks}
Use the same mark times as the rate $s$ varies. Conditional on the graph, a
component of mass $z_i$ receives its first mark at an exponential time of rate
$z_i$, independently across components. Write $M_n(s)$ for the total marked
mass under this coupling. Set \mbox{$M_n(0)=0$}.

\begin{lemma}\label{lem:joint}
For any finite list of positive rates $s_i$,
\[
                 (M_n(s_i))_i\ \stackrel{\rm law}{=}\ (R_n(s_i)-s_i/q)_i,
\]
where the same clocks are used at all levels on the right.
\end{lemma}
\begin{proof}
Compare the entire lists of reached sets in the graph and the queue of
Lemma~\ref{lem:graph-queue}. Induct on the number of vertices and for each
vertex set on the number of observations. An empty list needs no comparison.
Choose a largest observed level $r$, and condition by splitting according to
the reached set $B$ at $r$ in a vertex set $S$. If $B$ is proper, the exterior
conditions in that lemma have probability $e^{-x(S\setminus B)(r+q x(B))}$
in either experiment. They keep all observations through $r$ inside $B$,
since the iterations at earlier levels are bounded by those at $r$. Inside $B$
the prescribed observations, including reaching all of $B$ at $r$, agree in
law by induction on the vertices. For $B=S$ subtract these proper cases from
the probability of the prescribed observations with the chosen one omitted.
This probability agrees by induction on the list length. The argument includes
ties. The mass identity follows from Lemma~\ref{lem:queue}.
\end{proof}

\begin{lemma}\label{lem:jointpassage}
Under \eqref{eq:target}, $M_n$ converges in finite-dimensional distributions
to $s\mapsto T_t(s)$ on positive levels.
\end{lemma}
\begin{proof}
Fix a finite list of levels $s_i$ and positive times $u_i$.
On each interval $[0,u_i]$ use the grid of $k^2$ equal cells from
Theorem~\ref{thm:profile-supremum}. The grid maxima converge jointly for
fixed $k$, since their union is finite. The probability of any approximation
error above $\epsilon$ tends to zero uniformly in $n$ as $k\to\infty$ by
\eqref{eq:mesh} and a union bound. The Brownian maxima converge by continuity.
Thus $(D^{(n)}(u_i))_i\conv(D_t(u_i))_i$. Each coordinate avoids its threshold
$s_i$ almost surely by Lemma~\ref{lem:wiener}. Testing the joint upper orthant
gives joint convergence of the first-passage times by Lemma~\ref{lem:queue}.
The shifts vanish by Corollary~\ref{cor:reference}. Apply Lemma~\ref{lem:joint}.
\end{proof}

\subsection{Reconstructing a list from the mass increments}
For $T>0$, $k\ge1$ and a nondecreasing function $M$ with $M(0)=0$ denote by
$S_{T,k}(M)$ the sorted increments on the grid $0,T/k,\ldots,T$, padded by
zeros. Denote decreasing rearrangement by a down arrow. We use the bounded
metric $d(z,w)=\min(1,\|z-w\|_2)$.

\begin{lemma}\label{lem:sorting}
Let $z$ be a finite list of positive masses, with mark times $a_i>0$ and
$M(u)=\sum_{a_i\le u}z_i$. Put
\[
 U=\sum_{a_i>T} z_i^2,\qquad
 V=\sum_{i\ne l}z_i z_l\,
     \ind_{\{a_i,a_l\ \text{in the same grid interval}\}},
\]
using intervals open on the left and closed on the right in $[0,T]$.
Then
\[
                    \|z^\downarrow-S_{T,k}(M)\|_2^2\le U+V .
\]
\end{lemma}
\begin{proof}
Let $w_j$ be the sum in interval $j$ and $p_j$ its largest mass, or zero if empty.
Choose an index attaining the maximum in each nonempty interval. The intervals
are disjoint, so these indices are distinct and $p_i^\downarrow\le z_i^\downarrow$. By rearrangement,
\[
 H:=\sum_{a_i\le T}z_i^2
    \le\sum_j p_j w_j\le\sum_j p_j^\downarrow w_j^\downarrow
    \le\langle z^\downarrow,w^\downarrow\rangle .
\]
The squared norms of $z$ and $w$ are $H+U$ and $H+V$.
Expanding the distance proves the claim. The same rearrangement inequality
shows that sorting is a contraction for Euclidean distance on equal-length
lists, so a fixed sample depends continuously on the readings.
\end{proof}

The total squared mass of the input need not have a known expectation. A large
missed tail would force a visible amount of marked mass by the terminal level.
This allows a bound using a bounded continuous test of that reading alone.
Write $\clip_\eta(u)=\min(1,\max(0,2u/\eta))$ for $\eta>0$.

\begin{lemma}\label{lem:risk}
Let the times in Lemma~\ref{lem:sorting} be independent exponentials of
rates $z_i$. Choose $h,T>0$ and an integer $k\ge1$ with
\[
 \eta=h^2,\qquad T^2\eta\ge8,\qquad
       \frac{T^2}{k}\left(2\eta+(T\eta/2)^2\right)^2\le\eta .
\]
Then uniformly over finite lists,
\[
 \E d\big(z^\downarrow,S_{T,k}(M)\big)
   \le 3h+2\E\clip_\eta(M(T)/T).
\]
\end{lemma}
\begin{proof}
Set $H=\E U=\sum_i z_i^2 e^{-Tz_i}$ and $G=\sum_i z_i^2$.
By independence and $1-e^{-a}\ge ae^{-a}$,
\[
 \E M(T)\ge TH,\qquad \Var M(T)\le H,\qquad
 \E V\le T^2G^2/k .
\]
For the last bound each interval has chance at most $T z_i/k$ of containing
$a_i$. If $H\ge\eta$, Chebyshev gives
$\PP\{M(T)<T\eta/2\}\le4/(T^2 H)\le1/2$.
If $H\le\eta$ and $G\ge2\eta+(T\eta/2)^2$, use
$G\le U+M(T)^2$. By Markov's inequality $U\le2\eta$ with probability at
least $1/2$, again giving $M(T)\ge T\eta/2$ with probability at least $1/2$.
In either case twice the expected clipped reading bounds one.
In the remaining case $\E(U+V)\le2\eta$. Lemma~\ref{lem:sorting}
and $h d\le h^2+d^2$ give the bound $3h$.
\end{proof}

\begin{lemma}\label{lem:regular}
Almost surely $f=-W_t$ starts at zero, is continuous, tends to infinity and
satisfies
\[
 f(u+r)-f(u)\longrightarrow\infty\quad(u\to\infty,\ r>0),\qquad
 T_t(s)/s\longrightarrow0\quad(s\to\infty).
\]
On every nondegenerate flat interval of $D_t$ the path $f$ lies strictly
below the maximum in the interior.
\end{lemma}
\begin{proof}
The growth assertions follow from $B(u)=o(u)$ almost surely, by the strong
law for Brownian motion or by time inversion and continuity at zero.
For the last assertion a contact at an interior point $w$ would give
rational $c<d<w<e$ inside the interval with $D_t(c)=\max_{[d,e]}f$.
But $D_t(c)+B(c)$ depends on the path through $c$ and $\max_{[d,e]} f+B(d)$
only on increments after $d$. Their difference would determine the independent
diffuse increment $B(d)-B(c)$. This event is null for each rational triple.
\end{proof}

\begin{lemma}\label{lem:samplelimit}
There are deterministic $T_j\to\infty$, $k_j\ge1$ with $T_j/k_j\to0$
such that $S_{T_j,k_j}(T_t)$ converges almost surely in $\ell^2$ to a
measurable random vector $Z$. For every array satisfying \eqref{eq:target},
$Z_n\conv Z$ in $\ell^2$.
\end{lemma}
\begin{proof}
Put $h_j=2^{-j}$. For each $j$, Lemma~\ref{lem:regular} and dominated
convergence allow $T_j\ge j+1$ so large that $T_j^2h_j^2\ge8$ and
\[
      \E\clip_{h_j^2}(T_t(T_j)/T_j)<h_j.
\]
Take $k_j$ large enough for Lemma~\ref{lem:risk} and $T_j/k_j\le h_j$.
Abbreviate the sampling map by $S_j$. Apply Lemma~\ref{lem:risk} given the
graph. By Lemma~\ref{lem:jointpassage}, for each fixed $j$,
\begin{equation}\label{eq:risk}
               \E d(Z_n,S_j(M_n))\le 5h_j
                    \qquad\text{for all sufficiently large }n .
\end{equation}

Use the equal-weight array of Corollary~\ref{cor:reference} to compare two
successive samples. Their expected distance is at most $5(h_j+h_{j+1})$
for large $n$, by \eqref{eq:risk} and the triangle inequality.
Lemma~\ref{lem:jointpassage} on the union of their grids transfers this bound
to the expected distance between $S_j(T_t)$ and $S_{j+1}(T_t)$, by continuity
of sorting. The sum of these distances is finite almost surely. Completeness
gives the limit. Each reading $T_t(s)$ is measurable by the running maximum
test in Lemma~\ref{lem:wiener}, so the limit is measurable when set to zero
off the convergence event.

For any array satisfying \eqref{eq:target}, test by a bounded Lipschitz
function for $d$. Replace $Z_n$ by $S_j(M_n)$ using \eqref{eq:risk},
take $n\to\infty$ for fixed $j$ and then let $j\to\infty$.
Bounded convergence gives the test expectation at $Z$.
These tests determine weak convergence.
\end{proof}

\subsection{Identifying every excursion length}
\begin{lemma}\label{lem:excursions}
On the event of Lemmas~\ref{lem:regular} and~\ref{lem:samplelimit}, the coordinates
of $Z$ are the excursion lengths of $W_t+D_t$ in decreasing order with
multiplicities.
\end{lemma}
\begin{proof}
Write $P(s)=T_t(s)$, including $P(0)=0$. Continuity gives
$f(P(s))=s$ and $f(u)<s$ for $0\le u<P(s)$.
An excursion $(a,b)$ has a level $l=f(a)=D_t(a)=f(b)$.
Different excursions have different levels by strict interior inequality in
Lemma~\ref{lem:regular}. For $x\le l<y$ we have $P(x)\le a$ and $P(y)\ge b$.
Thus in level space we use grid intervals closed on the left and open on the
right. Every finite family of excursions longer than $r>0$ is eventually
covered by distinct increments of the sampled inverse, each at least as long
as the corresponding excursion. A threshold strictly between $r$ and the
shortest of these lengths shows that $Z$ has at least as many coordinates
above $r$.

Conversely, if $Z$ has at least $m$ coordinates above $r$, choose $r'>r$
so that these coordinates still exceed $r'$. For each large $j$ there are
$m$ distinct inverse intervals $[a,b]$ longer than $r'$.
Their interiors are disjoint and
$f(b)-f(a)=T_j/k_j\to0$. They lie in a common compact interval.
Indeed, for large $a$ the difference $f(a+r')-f(a)$ exceeds one, impossible
before $b$ once the mesh is at most one. Bounded starts give bounded ends
since $f$ tends to infinity and $b$ is a first passage.

Extract a common convergent subsequence of endpoints. Starts stay separated
by at least $r'$ and the limiting intervals have lengths at least $r'$.
On each limit interval $[a,b]$, continuity gives $f(a)=f(b)$ and every
value before $b$ is at most $f(b)$ by the first-passage property.
The running maximum is constant on $[a,b]$, and strict interior inequality
makes $(a,b)$ an excursion. Thus the threshold counts agree for every
$r>0$, which determines the nonnegative ranked list.
\end{proof}

Lemmas~\ref{lem:samplelimit} and~\ref{lem:excursions} construct $X(t)$ as a
measurable $\ell^2$ vector and prove sufficiency in the main theorem.
They require no prior tightness assertion for the ranked lists.

\section{Discussion}
\subsection{Mathematical implications and limitations}
The mass sequence forgets the names and the membership of the components.
The converse explains why it still detects an individual input of order
$\sigma_2$. In exploration units that input results in a jump of positive
height. Its compensating drift might move early passage times back toward
their reference values. Once the early probabilities match to leading order,
however, the jump itself can only delay a crossing.

For a concrete boundary case, take $n$ weights $n^{-2/3}$ and one extra weight
$a n^{-1/3}$ with $a>0$ at $q=n^{1/3}+t$ for large $n$. Deleting the extra
vertex gives the Brownian limit. Keeping it gives $q x_*\to a$, which precludes
that limit by the main theorem and Corollary~\ref{cor:reference}. Even imposing
the first two conditions in \eqref{eq:target} allows a persistent weight.
Multiply the entire row by $\lambda=(1+a^3)^{1/3}$ and use $q=1/\sigma_2+t$
with the rescaled $\sigma_2$. Then
\[
 \sigma_3/\sigma_2^3\to (1+a^3)/\lambda^3=1,\qquad
                 x_*/\sigma_2\to a/\lambda>0 .
\]
Thus a criterion involving deletion must say which graph is observed.

\subsection{Open questions and promising directions}
Does one marked law distinguish two general entrance profiles with jumps?
The comparison in Proposition~\ref{prop:identify} uses the absence of jumps
in the reference path. Even when both jump profiles are square summable,
their increasing parts need not be ordered. Observations at several marking rates might
first recover the large clocks through their no-arrival probabilities.

A quantitative converse would ask which errors in the marked distribution
allow a given value of $x_*/\sigma_2$. The passage probabilities near zero
are exponentially small, so a uniform absolute error can hide the prefactor
used in Lemma~\ref{lem:short-budget}. A useful initial case is a single exceptional
vertex above a uniform row. For matched drifts, how often does the exceptional clock
prevent a crossing?
The proof of Proposition~\ref{prop:identify} gives an event on which this happens.
Its probability depends on the width of a Brownian tube.

\subsection{AI usage}
The-Anh Vu-Le directed the research. AI systems developed and checked the
mathematical arguments, prepared the manuscript, wrote the Lean proofs and
performed finite computations. Independent automated review examined the
exploration law, compactness, the passage estimates and the correspondence
between the mathematical and formal statements. Human expert review remains open.

\subsection{Lean formalization}
The formalization~\cite{lean} proves the main theorem in both directions
and Theorem~\ref{ext:mark}. The input graph law is specified by the probability
that any given set of edges is absent. On a finite set these probabilities
determine the independent-edge law by inclusion and exclusion.
The ranked conclusion uses bounded continuous tests on $\ell^2$.
The marked criterion uses convergence of distribution functions at every
positive time, equivalent here by Lemma~\ref{lem:wiener} and nonnegativity.

The proofs construct a continuous Brownian motion and work on any space
carrying such a motion. They include the fluctuation estimates, convergence
of the running supremum, identification at a single level and construction
of a measurable ranked sequence by nested marks. For an infinite sequence
the marking kernel acts on bounded Lipschitz tests by taking limits over
finite prefixes. The finite-dimensional calculation uses uniform grids. The joint
passage argument approximates
the readings on a common grid and uses their marginal limits to control the
error. The general unequal-grid calculation in the text and the rescaled
boundary example are outside the formal statements. The proof of sufficiency
in Lean uses Section~\ref{sec:reconstruct}.


\begin{thebibliography}{99}

\bibitem{A}
D. Aldous, \emph{Brownian excursions, critical random graphs and the
multiplicative coalescent}, Ann. Probab. \textbf{25} (1997), 812--854.
\doi{10.1214/aop/1024404421}.

\bibitem{AL}
D. Aldous and V. Limic, \emph{The entrance boundary of the
multiplicative coalescent}, Electron. J. Probab. \textbf{3} (1998),
paper 3, 1--59.
\doi{10.1214/EJP.v3-25}.

\bibitem{BDW}
N. Broutin, T. Duquesne and M. Wang,
\emph{Limits of multiplicative inhomogeneous random graphs and
L\'evy trees: limit theorems}, Probab. Theory Related Fields
\textbf{181} (2021), 865--973.
\doi{10.1007/s00440-021-01075-z}.

\bibitem{L}
V. Limic, \emph{The eternal multiplicative coalescent encoding via
excursions of L\'evy-type processes}, Bernoulli \textbf{25} (2019),
2479--2507. \doi{10.3150/18-BEJ1060}.

\bibitem{lean}
T.-A. Vu-Le, \emph{Entrance}, Lean~4 formalization of the entrance criterion for
Brownian component masses (2027).
\par{\raggedright\url{https://github.com/vltanh/network-science-open-questions/tree/93226861d65a122d10a356447428da906bc721e3/answers/packages/aldous1997.2-entrance/lean}.\par}
\end{thebibliography}
\end{document}